\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Christopher D. Long},
  pdftitle={The Riemann Hypothesis for Signed Type III Weight Enumerators and Sharp Extremal Bounds at q=3/2},
  pdfkeywords={Riemann hypothesis analogue, zeta polynomials, formal weight enumerators, Type III, MacWilliams transform, extremal bounds}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\D}{\mathcal D}
\newcommand{\C}{\mathbb C}

\newcommand{\ii}{\mathrm i}
\newcommand{\prop}{\mathrel{\propto}}
\title{The Riemann Hypothesis for\\
Signed Type III Weight Enumerators\\
and Sharp Extremal Bounds at $q=3/2$}
\author{Christopher D. Long}
\date{December 6, 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove Duursma's analogue of the Riemann hypothesis for every
extremal signed Type III weight enumerator. All its zeta zeros lie on
$|T|=1/\sqrt3$. A weighted derivative identity transfers the zero
location from a comparison polynomial to the signed family.
At $q=3/2$ we prove both first-weight bounds in Chinen's Conjecture 5.
For each admissible degree and MacWilliams sign we determine
the unique extremal and the sign of its first nonzero weight coefficient.
In all eight families our lower bound for the fraction of zeta zeros on
$|T|=\sqrt{2/3}$ tends to two thirds. Rigorous sign counts place all
zeros on this circle and prove simplicity through degree 2400.
The two all-degree Riemann hypotheses at $q=3/2$ remain open.
\end{abstract}
{\small\noindent\textbf{Keywords.} Riemann hypothesis analogue, zeta polynomials, formal weight enumerators, Type III, MacWilliams transform, extremal bounds.\par}

\section{Two questions about divisibility by three}
Let $\sigma_q(x,y)=(x+(q-1)y,x-y)/\sqrt q$. We consider homogeneous
forms $W=x^n+\sum_{j=d}^n A_jx^{n-j}y^j$ over $\C$, $A_d\ne0$,
with $3\mid j$ whenever $A_j\ne0$. We call $d$ the first weight.
Extremality means that $d$ is maximal in the specified degree and
MacWilliams eigenspace. Following Duursma \cite{du} and Chinen
\cite[Definition 2]{three}, the zeta polynomial of degree at most
$n-d$ is defined by
\begin{equation}\label{zeta}
 [T^{n-d}]\frac{P(T)}{(1-T)(1-qT)}
 (xT+y(1-T))^n=\frac{W(x,y)-x^n}{q-1}.
\end{equation}
In particular $P(0)=A_d/((q-1)\binom nd)\ne0$.
Duursma formulated a Riemann hypothesis analogue for self-dual codes
\cite[Definition~4.1]{duRH}. The classical hypothesis places the nontrivial
zeros of $\zeta(s)$ on $\operatorname{Re}s=1/2$. The substitution
$T=q^{-s}$ maps this line to $|T|=q^{-1/2}$. We say that $W$
satisfies RH if every zero of $P$ lies on this circle.

Chinen asked whether every extremal ternary formal weight enumerator
of negative sign satisfies RH \cite[Section 4, p.~172]{early}.
His later paper \cite{three} proves a first-weight bound and a degree
transport at $q=3$, then raises separate questions about extremality
and RH at $q=3/2$. Differentiating \eqref{zeta} explains the difference
between our conclusions. At $q=3$ a comparison polynomial controls
the entire trace. At $q=3/2$ a residual factor of growing degree limits
the number of zeros we can locate.

\begin{theorem}\label{tern}
At $q=3$ put $G_4=x^4+8xy^3$, $C_6=x^6-20x^3y^3-8y^6$.
Every normalized extremal in $C_6\C[G_4,C_6^2]$ satisfies RH.
This holds for $n=12k+6+4\nu$, $k\ge0$, $\nu=0,1,2$.
\end{theorem}
Together with \cite[Theorem A]{first} this covers the four signed
classical types. The invariant ternary result in \cite{gleason}
has a different MacWilliams sign.

\begin{theorem}\label{half}
At $q=3/2$ let $\epsilon=0,1$ index the sign $(-1)^\epsilon$
in Chinen's rings \cite[(1.4)--(1.8)]{three}, specified below.
In positive degree $n=24k+6\nu+12\epsilon$, $k\ge0$, $0\le\nu\le3$,
there is exactly one normalized extremal. It satisfies
\[
 d=3k+3,\qquad (-1)^\epsilon A_d>0.
\]
For $k\ge2$, at least $12k-4+4\nu+6\epsilon$ of the
$18k-4+6\nu+12\epsilon$ zeta zeros lie on the critical circle,
counting multiplicities.
\end{theorem}
The first assertion gives both sharp bounds in \cite[Conjecture 5]{three}.
The second is partial progress on the distinct question following
that conjecture.

\section{The ternary differential transform}
The identity $G_4^3-C_6^2=64\Delta$, $\Delta=y^3(x^3-y^3)^3$,
gives the triangular basis $C_6G_4^{3(k-j)+\nu}\Delta^j$,
$0\le j\le k$. At $x=1$ the lowest monomial of each element is
$y^{3j}$ with coefficient one. Successive cancellation and the
upper bound of \cite[Theorem 1.1]{three} give a unique rational
extremal with first weight $d=3k+3$.

Write $f_j=[z^j]f$ and
$\D_{p,N}f=\sum_{j=0}^N(p+j)!(p+N-j)! f_jz^j$.
For $a=\sqrt3$ put
\[
 U=1+az+z^2,\quad B=(1+z^2)(1+4z/a+z^2),\quad
 J=(1-z^2)(U^2+z^2).
\]
For $k\ge1$ set $m=3k-1$, $N=2m+6+4\nu$. Up to a nonzero scalar
we have
\begin{equation}\label{terntrans}
 (1+z^2)P(z/a)\prop\D_{m,N}(U^mJB^\nu).
\end{equation}
Indeed let $L(X,Y)=Y(8X^3-Y^3)$ and $A=y(x^3-y^3)$.
By \cite[Proposition 4 and its application]{three},
$A^{d-4}$ divides $L(\partial)W$. The quotient has sign minus,
weights divisible by three and degree $n-4-4m=6+4\nu$.
The quotient is therefore proportional to $C_6G_4^\nu$.
It is nonzero by the $-\partial_y^4$ term at weight $d$.
Now $L(T,1-T)=-(1-T)(1-3T)(1+3T^2)$, and at $(1+w,w)$
the three forms $A/w,C_6,G_4$ give $U(aw),J(aw),B(aw)$,
respectively. Apply $L(\partial)$ to \eqref{zeta} at these arguments.
The coefficient of $w^{m+j}$ on the differentiated left is proportional
to $\binom{n-4}{m+j}[T^j]((1+3T^2)P(T))$, with a common scalar.
Since $n-4=2m+N$, division by the binomial and scaling gives
\eqref{terntrans}. The signed functional equation
\cite[p.~445, (2.1)]{ky} gives $\deg P=n+2-2d$, hence
$\deg((1+3T^2)P)=n+4-2d=N$. As $n-d=m+N$, this accounts
for every coefficient.

\subsection{Two preservation facts}
We use the circle count of \cite[Section 2]{gleason}, also
\cite[Lemma 3.3]{first}. For $f$ of degree $N$ with $z^N\overline{f(1/\bar z)}$ proportional to $f(z)$,
inserting a factor $1+cz$, $|c|=1$, increases the unit-root count
of $\D_{p,N}f$ by at least one when the index $N$ is increased
accordingly. To see this, put $S=\D_{p,N}f$ and $E=z\,d/dz$.
The transformed product equals
$(p+N+1-E)S+cz(p+1+E)S$. Since the weights are symmetric,
$S(e^{2\ii t})=\kappa e^{\ii Nt}h(t)$ for a constant phase $\kappa$
and real $h$. With $c=e^{-2\ii\alpha}$ and $b=2p+N+2$ the new
expression, after removal of a nonvanishing factor, is
\[
 b\cos(t-\alpha)h(t)+\sin(t-\alpha)h'(t)
 =\frac{(\sin^b(t-\alpha)h(t))'}{\sin^{b-1}(t-\alpha)} .
\]
Rolle's theorem on $(\alpha,\alpha+\pi)$ counts a zero in each gap,
since the function before differentiation vanishes at both endpoints.
Interior multiplicities drop by one, while at the common endpoint a
zero of order $u$ retains its order by the factor $b+u$. This proves
the count, including multiple roots.

\begin{lemma}\label{weighted}
For a nonzero real polynomial $H$ with all roots in $[-2,2]$,
$|a|\le2$ real and $\lambda>0$, the polynomial
$(x-a)H'(x)+\lambda H(x)$ has the same degree and all roots in $[-2,2]$.
\end{lemma}
\begin{proof}
The leading coefficient is multiplied by $\deg H+\lambda$.
Away from $a$ and the roots $t$ of $H$, the equation is
$\sum_t\operatorname{mult}_t(H)/(x-t)+\lambda/(x-a)=0$.
Combining coincident poles, the left side decreases from positive to
negative infinity in each gap. Roots distinct from $a$ retain their
multiplicities less one, and a root at $a$ keeps its full multiplicity.
This accounts for the degree, also when $H$ is constant.
\end{proof}

\section{A weighted derivative identity}
Let $r\ge2$, $\nu=0,1$, and define
\[
 M=2r+4\nu,\quad g=M/2,\quad \lambda=r+\nu+\tfrac12,\quad
 K=4r+6\nu+1,\qquad V=1-az+z^2.
\]
With $S=\D_{r,M}(U^rB^\nu)=z^gH(z+z^{-1})$, the real polynomial
$H$ exists by reciprocity. Put $R=\D_{r-2,M+2}(U^{r-2}JB^\nu)$.
We claim
\begin{equation}\label{weight}
 R=-\frac{2}{r(r-1)K}\{V(E-g)S-\lambda(1-z^2)S\}.
\end{equation}
For a coefficient proof take $f=U^r B^\nu$. Dividing the coefficient
of $z^j$ inside the braces by $(r-2+j)!(r+M-j)!$ gives
\begin{align*}
 &(j-K/2)(r+j)(r+j-1)f_j\\
 &\quad-a(j-1-g)(r+j-1)(r+M-j+1)f_{j-1}\\
 &\quad+(j-2-g+\lambda)(r+M-j+2)(r+M-j+1)f_{j-2},
\end{align*}
with missing coefficients zero. This is the coefficient of $\mathcal L f$ for
\begin{align*}
 \mathcal L={}&(E-K/2)(E+r)(E+r-1)-az(E-g)(E+r)(r+M-E)\\
 &+z^2(E-g+\lambda)(r+M-E)(r+M-1-E).
\end{align*}
Direct substitution for $\nu=0,1$ yields
\[
 \frac{\mathcal L f}{f}
 =-\frac{r(r-1)K}{2}(1-z^2)\left(1+\frac{z^2}{U^2}\right).
\]
For an explicit check with $r$ indeterminate, replace each $E^j$
in the expanded operator by $p_j$ where $p_0=1$ and
$p_{j+1}=zp_j'+z(rU'/U+\nu B'/B)p_j$ for $j=0,1,2$.
Multiplication by $U^3 B^3$ clears denominators, leaving a polynomial
identity using $a^2=3$. Restoring the factorials proves \eqref{weight}.
Since $(E-g)S=(z^2-1)z^{g-1}H'(x)$ for $x=z+z^{-1}$, we obtain
\begin{equation}\label{trace}
 R=\frac{2(1-z^2)z^g}{r(r-1)K}
       \big((x-a)H'(x)+\lambda H(x)\big).
\end{equation}

\subsection{Support of the comparison polynomial}
We include the comparison estimate from \cite[Section 5]{gleason}.
For $\nu=0$ the circle count applies successively to all factors of
$U^r$. For $\nu=1$ begin with $1+4z/a+z^2$ and insert the other
factors. At most two roots of $S$ can lie off the circle. Its coefficients
are positive, and reality and reciprocity would require a quartet for
any nonreal exception. It suffices to exclude a negative reciprocal pair.

Write $u=t(1-t)$, $A_0=2+\sqrt3$, $D_0=2+4/\sqrt3$. By integrating
the factorial weights termwise for $\nu=1$,
\[
 \frac{S(-1)}{(4r+5)!}
 =\int_0^1 [u(1-A_0u)]^r(1-2u)(1-D_0u)\,dt .
\]
The base is nonnegative. On $[1/8,1/4]\cup[3/4,7/8]$ we have
$7/64\le u\le3/16$. Concavity and $A_0<15/4$ give
$u(1-A_0u)>1/20$ there, and $D_0<13/3$ gives
$(1-2u)(1-D_0u)>15/128$. The negative part requires
$u>1/D_0>3/13$ and has length less than $1/2$ in $t$.
There $A_0>11/3$ gives $u(1-A_0u)<6/169<1/20$ by monotonicity,
and $(1-2u)(D_0u-1)<(7/13)(1/12)$. Consequently
\[
 S(-1)/(4r+5)!>(15/512-7/312)20^{-r}>0 .
\]
A negative reciprocal pair would give a negative value, as each remaining
conjugate pair gives a positive factor and the leading coefficient is
positive. Thus $H$ has all its roots in $[-2,2]$ in both cases.

\begin{proof}[Proof of Theorem~\ref{tern}]
Take $r=m+2=3k+1$ for $k\ge1$, $\nu=0,1$.
By Lemma~\ref{weighted} and \eqref{trace}, all roots of $R$ have
modulus one. Equation~\eqref{terntrans} proves the claim.
Chinen's transport \cite[Theorem 1.2]{three} gives
$P_{12k+14}=(1-3T+3T^2)P_{12k+18}$, subscripts indicating degree
of the form. The quadratic has critical-circle roots, giving $\nu=2$
for all $k\ge0$. In degrees 6 and 10 the polynomials are proportional to
$3T^2-1$ and $(3T^2-1)(9T^4+1)$ by \eqref{zeta}, as in
\cite[p.~172]{early}.
\end{proof}

For $\nu=0$, the same calculation with arbitrary $a\in[-2,2]$ and
$U=1+az+z^2$ replaces $z^2/U^2$ in $\mathcal L f/f$ by
$(4-a^2)z^2/U^2$. Thus for every $m\ge0$ the polynomial
$\D_{m,2m+6}(U^m(1-z^2)(U^2+(4-a^2)z^2))$ has only unit roots.
Here one uses $r=m+2$ and Lemma~\ref{weighted}, including the endpoints.

\section{Sharp first weights at the second parameter}
We now set $q=3/2$ and use fresh generator notation.
Set $u=y^3$ at $x=1$. Homogeneity recovers the full forms from this specialization. Write
\[
 \begin{split}
 G&=1+5u/2-u^2/8,\qquad B=1-11u-11u^3/8-u^4/64,\\
 C&=(1-u)(1+u/8),\qquad D=uC^3 .
 \end{split}
\]
Here $G,B$ are Chinen's generators $\eta_6,\eta_{12}$, of signs $+,-$.
Direct multiplication gives $G^4-B^2=32D$ and $G^4-\eta_{24}(1,y)=10D$.
Thus the positive ring is $\C[G,D]$ with homogeneous degrees $6,24$, and the negative eigenspace is $B\C[G,D]$.

Write $n=24k+6\nu+12\epsilon$, where $0\le\nu\le3$, $k\ge0$, and put $a=4k+\nu$. In degree $n$ the forms are precisely
\[
 W(1,y)=B(u)^\epsilon G(u)^a H(s),\qquad
 s=D/G^4=u+O(u^2),\qquad \deg H\le k.
\]
Let $u=u(s)$ be the formal inverse. Matching weights $0,3,\dots,3k$ to $1,0,\dots,0$ uniquely specifies $H$ as the degree-$k$ Taylor truncation of $F(s)=B(u(s))^{-\epsilon}G(u(s))^{-a}$. Thus the next weight coefficient is $A_{3k+3}=-[s^{k+1}]F(s)$. Its strict sign proves the first assertion of Theorem~\ref{half}.

\subsection{The first surviving coefficient}
For positive sign, Lagrange inversion with $u=sG(u)^4/C(u)^3$ gives
\begin{equation}
 A_{3k+3}=\frac{a}{k+1}[u^k]
 \frac{G'(u)G(u)^{3-\nu}}{C(u)^{3k+3}}.\label{plus}
\end{equation}
Here $a>0$ because $n>0$. The needed positivity follows from
\[
  C=1-7u/8-u^2/8,\qquad
  G=C+27u/8,\qquad G'=31/14+2C/7+u^2/28 .
\]
For $r\ge1$, $C^{-r}$ has strictly positive coefficients at every order. Expanding $G^{3-\nu}$ in powers of $27u/8$ leaves only nonnegative terms after using the displayed formula for $G'$. Indeed the smallest denominator exponent before multiplication by $G'$ is $3k+\nu\ge1$. The constant choice in the numerator expansion already gives a strictly positive contribution to \eqref{plus}.

For negative sign the residue form of coefficient extraction avoids differentiating $1/B$. The identity
\[
 G D'-4D G'=BC^2
 \quad\text{gives}\quad
 ds=BC^2G^{-5}\,du .
\]
The factor $B$ cancels the denominator of $F$. Consequently
\begin{align}
 -A_{3k+3}
 &=\operatorname*{Res}_{u=0}\frac{1}{B G^a}
       \left(\frac{G^4}{D}\right)^{k+2}\frac{BC^2}{G^5}\,du\notag\\
 &=[u^{k+1}]\frac{G^{3-\nu}}{C^{3k+4}}>0.\label{minus}
\end{align}
For the inequality, expand $G=C+27u/8$ again. The term without $27u/8$ contributes a strictly positive coefficient of $C^{-(3k+1+\nu)}$. Every other term contributes a nonnegative coefficient. This completes the proof for both signs, including $k=0$.

\section{An octic transform for both signs}
For $k\ge2$ put $m=d-7=3k-4$, $L=n-8$, $N=L-2m$ and $K=L+1-m$.
Define
\[
 A=xy(x^3-y^3)(x^3+y^3/8),\qquad
 \Lambda(X,Y)=XY(X^3-8Y^3)(X^3+Y^3).
\]
The homogeneous lift of $D$ is $A^3$.
Let $\tau(x,y)=(x,\omega y)$ for a primitive cube root of unity
$\omega$. Direct substitution gives $A^{\sigma_q}=A$, $A^\tau=\omega A$,
and the same identities for $\Lambda$ under the transposes.
Thus $\Lambda(\partial)W$ has sign $(-1)^\epsilon$ under $\sigma_q$
and character $\omega^{-1}$ under $\tau$. Its $y$-order is precisely
$m$ by the term $-8\partial_x\partial_y^7$ at weight $d$.
The orbit of $y$ up to scalars contains all eight linear factors of $A$.
Indeed successive substitutions give $x-\omega^j y$, $x+\omega^j y/2$
and $x$ for $0\le j<3$. Hence $A^m$ divides the derivative.
The quotient is fixed by $\tau$ since $m\equiv-1\bmod3$.
It has degree $24+6\nu+12\epsilon$ and sign $(-1)^\epsilon$.
Using the invariant rings of \cite[Section 3]{three} and the first
coefficient, we obtain, for some real $\gamma$,
\[
 \Lambda(\partial)W\prop \mathcal W=A^mG^\nu B^\epsilon(G^4+\gamma A^3).
\]
Put $F(w)=w^{-m}\mathcal W(1+w,w)$, $s=\sqrt q$. We have
\begin{align}
 R(z)&=\sum_{j=0}^N \frac{[w^j]F(w)}{\binom L{m+j}}(z/s)^j
 \prop E_0(z/s)P(z/s),\label{oct}\\
 E_0(T)&=(3T^2-6T+4)(3T^2-3T+1).\notag
\end{align}
Indeed $\Lambda(T,1-T)=-2T(1-T)(1-qT)E_0(T)$. Differentiate
\eqref{zeta} and compare powers of $w$ at $(1+w,w)$ as before.
The extra $T$ leaves extraction at $n-d-1=L-m$.
The factor $(x-y)^m$ gives the degree bound $N$ for $F$,
and both endpoint coefficients are nonzero by the exact multiplicity
along $y=0$ and $x=y$. The degree bound $n-d$ for $P$ by itself
does not control all high coefficients of $E_0P$. Here we use
the signed functional equation for a MacWilliams eigenform
\cite[(2.1)]{ky}, giving $\deg P=n+2-2d=N-4$.
The four roots of $E_0$ have moduli $2/\sqrt3$ and $1/\sqrt3$,
all off the critical circle.

\subsection{Coordinates for the eight factors}
Put $\alpha=e^{5\pi\ii/12}$, $\beta=e^{-\pi\ii/12}$,
$\eta=e^{\pi\ii/4}$, $h=7-4\sqrt3$, $\lambda=h^2$, and
\[
 u=\frac{1+\alpha v}{1+\beta v},\qquad
 c=-\frac1{4s(\alpha-\beta)(1-\lambda)},\qquad
 c^3=-\frac1{192\sqrt3(1-\lambda)^3}.
\]
At $(x,y)=(1+v/s,v/s)$ direct multiplication gives
\begin{align*}
 A/(1+\beta v)^8&=c(1-u^4)(1-\lambda u^4),&
 G/(1+\beta v)^6&=u(1+hu^4)/(1+h),\\
 B/(1+\beta v)^{12}&=\mathcal B(u^4),&
 \mathcal B(t)&=\frac{(1-ht)(1+34ht+h^2t^2)}{(1-h)(1+34h+h^2)} .
\end{align*}
The last identity can also be squared using $B^2=G^4-32A^3$
and its sign fixed at $v=0$. It follows that
$\mathcal W=c^m(1+\beta v)^L u^\nu(1-u^4)^m V(u^4)$ with
\begin{align*}
 V(t)={}&(1-\lambda t)^m\left(\frac{1+ht}{1+h}\right)^\nu
 \mathcal B(t)^\epsilon\\
 &\quad{}\times\left(\frac{t(1+ht)^4}{(1+h)^4}
         +\gamma c^3(1-t)^3(1-\lambda t)^3\right).
\end{align*}
This real polynomial has degree at most $b=m+6+\nu+3\epsilon$
and $V(1)=(1-\lambda)^m>0$.

\subsection{A rational integral and its real zeros}
Integrating the binomial reciprocals in \eqref{oct} by the beta
formula and putting $v=zt/(1-t)$ for $z>0$ gives
\[
 R(z)\prop z^K\int_0^\infty
 \frac{\mathcal W(1+v/s,v/s)}{(v+z)^{L+2}}\,dv.
\]
Set $x=\eta(1-\beta z)/(1-\alpha z)$ and
$D_0(x)=x^2-\sqrt2 x+1$. Since $\alpha/\beta=\ii$, this maps
the unit circle onto the real projective line. With
\[
 S(x)=\int_1^{\ii}\frac{u^\nu(1-u^4)^m V(u^4)}
 {(1-\bar\eta xu)^{L+2}}\,du
\]
the substitution for $u$ gives
\begin{equation}\label{face}
 D_0(x)^K S(x)\prop(\eta\beta-\alpha x)^N
 R\left(\frac{\eta-x}{\eta\beta-\alpha x}\right).
\end{equation}
Indeed $(v+z)/(1+\beta v)=((1-\beta z)u-(1-\alpha z))/(\alpha-\beta)$
and $du/dv=(\alpha-\beta)/(1+\beta v)^2$. The degree bound
$\deg_u(u^\nu(1-u^4)^m V(u^4))\le\nu+4(m+b)=L-\nu$ implies that the integrand has a
rational primitive with no logarithmic term. Thus \eqref{face}
continues rationally. At $\eta,\bar\eta$ the right side is nonzero
by the end coefficients of $R$. Off-circle zeros correspond precisely
to finite nonreal zeros of $S$, counting multiplicity.

For $|x|<1$ integrate along the segments from $1$ to $0$ to $\ii$.
The coefficient of $x^j$, up to one common phase and scale, is
\[
 \sin((j+\nu+1)\pi/4)\binom{L+1+j}{j}
 \int_0^1 r^{j+\nu}(1-r^4)^m V(r^4)\,dr.
\]
For $y=(j+\nu+1)/4$ the integral equals
$m!M(y)/(4(y)_{m+b+1})$, using rising factorials and
\[
 M(y)=\sum_{i=0}^b ([t^i]V(t))(y)_i(y+m+1+i)_{b-i}.
\]
This follows termwise by substituting $r^4$ as the integration variable.
The leading coefficient is $V(1)>0$. The denominator removes the
indices $\nu+1+4i$, $0\le i\le m+b$, from the factors $j+1,\ldots,
j+L+1$, the last removed index being $L+1-\nu$. Let $\mathcal J$
be the remaining indices in $\{1,\ldots,L+1\}$ and $E=x\,d/dx$.
Summing the sine series yields
\[
 S(x)\prop\prod_{t\in\mathcal J}(E+t)
 M\left(\frac{E+\nu+1}{4}\right)f_\nu(x),\qquad
 f_\nu(x)=\frac{\sin((\nu+1)\pi/4)-x\sin(\nu\pi/4)}{D_0(x)}.
\]

Apply $M$ first. The denominator becomes $D_0^{b+1}$, with no
cancellation since the highest derivative raises both pole orders by
$b$. The real numerator has degree at most $2b+1$, hence at most
$2b$ nonreal zeros. To preserve this bound we use the Euler count
of \cite[Lemma 3.1]{first}. For completeness, if $p/D_0^a$ is in
lowest terms with positive decay order $\delta=2a-\deg p$, then
$E+t$ for $0<t<\delta$ gives numerator
$(xp'+tp)D_0-axpD_0'$ of degree $\deg p+2$ without pole cancellation.
On each open half-line $|x|^t p/D_0^a$ vanishes at both ends in the
limit, so Rolle's theorem gives at least one extra real zero there,
counting inherited multiplicities. A zero at zero retains its order.
Thus the nonreal count cannot increase. For $t=\delta$ take a limit
from below, isolating any nonreal zeros of the limit in small disks.
The pole calculation still prevents cancellation.

At infinity $f_\nu=\sum_{j\ge1}\sin((j-\nu-1)\pi/4)x^{-j}$.
All deleted indices have zero coefficients, a property preserved by
any polynomial in $E$. Take the integer shifts in increasing order.
Before $E+t$, every coefficient of $x^{-j}$ with $1\le j<t$
vanishes, either by deletion or because $E+j$ has already acted.
The decay order is therefore at least $t$. We conclude from
\eqref{face} that $R$ has at most $2b=6k+4+2\nu+6\epsilon$
off-circle zeros. Subtracting the four from $E_0$ in \eqref{oct}
proves the second part of Theorem~\ref{half}.

\section{Finite verification and its scope}
For $q=3/2$ we additionally verified every admissible degree through
2400. The numbers in the last column count simple critical-circle zeros.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Sign & Polynomials & Zeros\\\midrule
Positive & 400 & $360\,200$\\
Negative & 399 & $361\,392$\\\midrule
Total & 799 & $721\,592$\\\bottomrule
\end{tabular}
\end{center}
Here are details for reproducing the certificate.
The triangular cancellation above gives $W$ over $\mathbb Q$.
Differentiate \eqref{zeta} in $y$ and set $(x,y)=(1+w,1)$.
Then $[T^i](P(T)/(1-qT))$ equals $[w^{n-d-i}]W_y(1+w,1)$ divided by
$n(q-1)\binom{n-1}{d+i-1}$ for $0\le i\le n-d$.
This gives all of $P$ after multiplication and truncation.
For negative sign divide out $1-qT^2$ exactly. Normalize the
remaining polynomial $Q$ by its constant term, check
$\deg Q=2g$ and $Q_{g+i}=q^i Q_{g-i}$, where $Q_j=[T^j]Q$.

The real function $e^{-\ii g\theta}Q(e^{\ii\theta}/\sqrt q)$
is evaluated by the discrete Fourier transform with ball arithmetic
\cite{arb}, at precision $150+2g$ bits on the least power-of-two mesh
strictly larger than $12g$ for $g>0$. On $[0,\pi]$ omit values
whose sign is uncertain. In each case there are $g$ changes between
successive certified signs. The resulting distinct interior zeros
and their conjugates exhaust degree $2g$, proving simplicity and leaving
neither endpoint for $Q$. This also proves simplicity of the removed
roots. A constant $Q$ requires no test.

Run \path{q-3-2/verify_chinen.py} with argument \texttt{2400} and
python-flint 0.9.0 from \cite{code}, with assertions enabled.
The programs \path{q-3-2/verify_all_family_circle_count.py} and
\path{research/further-conjectures/verify_signed_type_iii_completion.py}
check the coordinate formulas and the weighted derivative identity,
the latter with $r$ indeterminate. The analytic results do not require
the degree-2400 computation. At $q=3/2$ a full RH proof would have to
eliminate the remaining allowance of $6k+2\nu+6\epsilon$ exceptions.
\paragraph{AI assistance.}
Under the direction of Christopher D. Long, OpenAI ChatGPT and Codex
assisted in developing the arguments, writing the manuscript and verification
programs, and checking the mathematics, computations and references.

\end{document}